\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads

\kiwititle{Linear extensions at fixed density}{Extremal rates for linear extensions at fixed comparability density}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
For each fixed $\delta$ between zero and one we determine the exponential rate of the minimum number of linear extensions of a poset with comparability density at most $\delta$, and of the maximum divided by $n!$ at density at least $\delta$. Both rates are given by the minimum Shannon entropy at prescribed collision probability. We prove a mixture inequality and use it to bound clique-polytope volumes for arbitrary graphs.
\end{abstract}
\maketitle

\section{Introduction}

How much freedom remains to order a finite set when a given
fraction of its pairs are already comparable? The maximum number
of extensions has factorial scale, whereas the minimum has
exponential scale. Both rates can be expressed by one scalar
entropy minimization.

For a fixed $0<\delta<1$ and a poset $P$ on $n$ elements, let $e(P)$ count linear extensions and $m(P)$ comparable unordered pairs. As in McDiarmid, Penman and Iliopoulos~\cite{MPI}, put
\[
 f^+(n,\delta)=\max_{m(P)\ge\delta\binom n2}e(P),
 \qquad f^-(n,\delta)=\min_{m(P)\le\delta\binom n2}e(P).
\]
All logarithms are natural. For $0<x\le1$ let $h(x)$ denote
the least Shannon entropy of a finite probability vector whose
squared masses sum to $x$. At $x=1/k$ this is simply $\log k$.
Between reciprocal integers one further, smaller mass enters.
On $[1/(k+1),1/k]$ with $k\ge1$, the minimum is attained by $k$ equal entries and one possibly smaller one. More precisely, for $0\le t\le1$,
\[
 x=\frac{k+t^2}{(k+t)^2},\qquad
 h(x)=\log(k+t)-\frac{t\log t}{k+t}.
 \tag{1}
\]
Here $0\log0=0$. \begin{theorem}\label{rates}For every fixed $0<\delta<1$ we have
\[
 \lim_{n\to\infty}(f^+(n,\delta)/n!)^{1/n}=e^{-h(1-\delta)},
 \qquad
 \lim_{n\to\infty} f^-(n,\delta)^{1/n}=e^{h(\delta)}.
\]
Successive antichain layers and disjoint chains attain the respective rates up to factors $e^{o(n)}$. Their size proportions converge to the minimizing masses in (1) at $1-\delta$ and $\delta$, respectively.
\end{theorem}

At $\delta=1/2$ the two limits are $1/2$ and $2$. McDiarmid,
Penman and Iliopoulos~\cite[Theorem 1]{MPI} bounded the roots between positive constants depending on $\delta$. At $\delta=1/k$, $k\ge2$, their Conjectures 12(a) and 13(a) in the arXiv version predict $1-\delta$ and $1/\delta$, respectively.
Theorem~\ref{rates} proves 13(a). As printed there, 12(a) holds for $k=2$ and fails for $k\ge3$. At $k=3$, for instance, the first limit is about $0.5971$, below $2/3$. The balanced layers in~\cite[(8)]{MPI} have limiting density $1-1/k$, at which the prediction is correct. A separate
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/31502eb23d812eb377de83afa024d0364b12ca75/projects/linear-extensions-and-order-polytopes/p6d-degree-bounds.md}{degree argument} in~\cite{Archive} proposes proofs of 12(b), 13(a) and 13(b). We do not use it.

For fixed numbers of elements and comparable pairs a semiorder attains the maximum~\cite{FT,MPI}. We approach the rates through graph polytopes. McDiarmid, Penman and Iliopoulos~\cite[\S7]{MPI} suggest studying clique-polytope volumes for more general graph classes. Write $K(G)$ for the nonnegative vectors summing to at most one on every clique and $S(G)$ for the convex hull of stable-set indicators.

\begin{theorem}\label{graph}
If $G_n$ has $n$ vertices and edge density tending to $\delta\in(0,1)$, then for $L=K$ or $S$,
\[
 \limsup |L(G_n)|^{1/n}\le e^{-h(1-\delta)},\qquad
 \liminf (n!\,|L(G_n)|)^{1/n}\ge e^{h(\delta)} .
\]
Each bound is sharp. Here $|\cdot|$ denotes Lebesgue measure.
\end{theorem}

The scalar entropy minimum is due to Harremoës and
Topsøe~\cite{HT}. We give a proof and extend it to an inequality
for mixtures. Applied to a random tight clique, this bounds the
product of the coordinates of a point in a clique polytope.
The graph entropy inequalities of Kahn and Kim~\cite{KK}, as stated in~\cite[(1)]{MPI}, leave a factor of up to $e$ per root. In the case of random interval orders, Nicolay~\cite[Theorem~1 and Corollary~3]{Nicolay}
determines the almost sure rate by covering the order polytope with
boxes, answering another question of~\cite[\S7]{MPI}. See also
Loots~\cite[Theorem~5.1 and Corollary~5.3]{Loots}. For the extremal problem we eliminate the loss by
bounding volume using an elementary dense case, proved below, of the
hypergraph container method of Balogh, Morris and
Samotij~\cite{BMS} and Saxton and Thomason~\cite{ST}.
Finally, Stanley's chain-polytope theorem~\cite{Stanley} and
Saint-Raymond's volume inequality~\cite{SR} (see also~\cite[Theorem 4.1]{Anti})
return us to posets. This geometric combination was used by
Bollobás, Brightwell and Sidorenko~\cite{BBS}.

\section{The scalar inequality}

For completeness minimize in any fixed feasible dimension by compactness, restricting to the positive support at a minimum. If not all entries coincide, the two constraint gradients are independent. Lagrange multipliers give $-1-\log z=\lambda+2\mu z$ for each positive entry $z$, hence at most two values $a>b>0$. If the smaller value were repeated, the tangent vector giving opposite infinitesimal changes on two such coordinates would have strictly negative Lagrangian second variation, since
\[
 -1/b-2\mu=-1/b+\frac{\log(a/b)}{a-b}<0.
\]
This contradicts the necessary second-order condition for a constrained minimum. The form follows, and the same value works in every feasible dimension since $k$ is determined by the indicated interval, with consistent endpoints. Inside each branch $dx/dt=-2k(1-t)/(k+t)^3$ and $dh/dt=k\log(1/t)/(k+t)^2$. Thus $h$ is continuous and strictly decreasing, with $h(x)\ge-\log x$ by Jensen.

\begin{lemma}[Mixtures] For independent identically distributed random variables $X,Y$ of finite support in $(0,1]$,
\[
 \mathbf E h(X)\ \ge\ h\big(\mathbf E\max(X,Y)\big).
 \tag{2}
\]

\end{lemma}
First we show that at any interior point $x$ of a branch in (1), and any $x\le y\le1$,
\[
 h(x)-h(y)\le 2(y-x)|h'(x)|.                                           \tag{3}
\]
Differentiation gives
\[
 2|h'(x)|=(k+t)\frac{\log(1/t)}{1-t}.
\]
This is increasing with $x$ on this branch. Indeed, as a function of $t$ its derivative has the sign of $(k+1)\log(1/t)-(k+t)(1-t)/t$, which is nonpositive by $\log(1/t)\le(1/t-t)/2$ and $(k+1)(1+t)\le 2(k+t)$. Thus $h$ is concave on the branch and we need only check (3) at the right endpoint $y=1/k$ to obtain the whole range $x\le y\le1/k$. Directly,
\[
 2(1/k-x)|h'(x)|-[h(x)-\log k]
 =\frac{t}{k}\frac{\log(1/t)}{1-t}-\log(1+t/k)\ge0 .
\]
For $y>1/k$ we have
$\log k-h(y)\le\log(ky)\le k(y-1/k)$
and $2|h'(x)|\ge k$, which proves (3) in general.

Suppose that $X$ takes two values $a<b$, with mass $\lambda$ at $a$. Then $\mathbf E\max(X,Y)=b-\lambda^2(b-a)$. With $x=b-\lambda^2(b-a)$, (3) says that
\[
 \lambda\longmapsto
 \frac{h(b-\lambda^2(b-a))-h(b)}{\lambda}
\]
has nonnegative derivative on each branch for $0<\lambda<1$. By continuity it is nondecreasing. Comparing to $\lambda=1$ proves (2).

Finally, on probability laws with a given finite support set and fixed $\mathbf E h(X)$, the functional $\mathbf E\max(X,Y)$ is concave in the law, since it is
$\int_0^1(1-\Pr(X\le z)^2)\,dz$.
It attains its minimum at an extreme point of this probability polytope. At most two entries there are positive, by the two linear constraints. Since $h$ decreases, this proves (2).

\section{From entropy to a graph}

For a graph $G$ on $n$ vertices, every stable set meets each clique in at most one vertex. Thus
\[
 K(G)=\{x\in\mathbb R^n_{\ge0}:\sum_{i\in A} x_i\le1 \text{ for every clique }A\}
 \supseteq S(G).
\]
\begin{proposition}
Every positive $x\in K(G)$ satisfies
$-n^{-1}\sum_i\log x_i\ge h(1-2|E(G)|/n^2)$.
\end{proposition}
Take a maximizer $x\in K(G)$ of $\sum_i\log x_i$, necessarily with positive entries. Put $y_i=1/(n x_i)$. The gradient of this objective divided by $n$ is $y$, so $y$ is a nonnegative linear combination of the indicator vectors of tight cliques. Indeed otherwise a separating direction increases the objective without increasing any tight constraint. Taking scalar products with $x$ shows that the coefficients sum to one. Thus $y$ consists of the vertex marginals of a random tight clique $A$.

Take an independent copy $B$, and put $c_A=\sum_{i\in A}x_i^2$. Tightness makes $(x_i)_{i\in A}$ a probability vector, so $0<c_A\le1$. For any supported pair $A,B$ and any $i\in A$ the neighbors of $i$ within $B$, together with $i$, form a clique. Since $B$ is tight, subtracting its members adjacent to $i$ leaves
\[
 \sum_{\substack{j\in B:\ j=i\text{ or }ij\notin E(G)}}x_j\ge x_i.
\]
Multiplying by $x_i$ and summing over $A$, and then interchanging the roles of the cliques, shows that the total weight $x_i x_j$ of such pairs in $A\times B$ is at least $\max(c_A,c_B)$. Its expectation is $1-2|E(G)|/n^2$, using $x_i y_i=1/n$ and counting ordered pairs including the diagonal. Consequently
\[
 -\frac1n\sum_i\log x_i
 =\mathbf E\left[-\sum_{i\in A}x_i\log x_i\right]
 \ge\mathbf E h(c_A)
 \ge h\big(1-2|E(G)|/n^2\big).
\]
The last step uses (2), $\mathbf E\max(c_A,c_B)\le 1-2|E(G)|/n^2$ and monotonicity. By maximality this proves the proposition. Minimizing the left side over $S(G)$ gives the uniform graph entropy in nats~\cite{CS}.

\section{Clique-polytope volumes for arbitrary graphs}

\begin{proposition}Let $G_n$ be arbitrary graphs on $n$ vertices with $\limsup_n (1-2|E(G_n)|/n^2)\le p$, where $0<p<1$. Then
\[
 \limsup_n |K(G_n)|^{1/n}\le e^{-h(p)}.                                  \tag{4}
\]
\end{proposition}
We use an elementary dense case of the hypergraph container principle. For fixed $r\ge1$ and $\zeta>0$, in any $r$-uniform hypergraph on $M$ vertices there is a family of at most $(M+1)^{O_{r,\zeta}(1)}$ containers such that every independent set is contained in some container and each container induces at most $\zeta M^r$ edges.

For $r=1$ take all vertices not forming singleton edges. Suppose $r\ge2$. Start with all vertices available. Keep $M$ equal to the original vertex count. At any current set, the vertices of induced degree below $\zeta M^{r-1}$ together induce at most $\zeta M^r$ edges, so add them as one possible container. If the independent set being enclosed includes a vertex of higher or equal degree, choose such a vertex $v$, branching over all choices. Its link, consisting of the edges containing $v$ with $v$ removed, is $(r-1)$-uniform. The independent set is also independent in this link on the current vertex set, in which $v$ itself is isolated. By induction branch over containers of the link inducing at most $(\zeta/2)M^{r-1}$ edges, and continue inside each of them. Each such branch removes at least $\zeta M/2$ vertices, since each removed vertex accounts for at most $M^{r-2}$ removed link edges. The bounded depth and polynomial branching prove the assertion. Consequently for fixed $r$ we may let $\zeta\downarrow0$ sufficiently slowly to obtain $\exp(o(M))$ containers, each inducing $o(M^r)$ edges.

Fix an integer $m\ge2$, $0<\tau<1$ and an integer $R\ge m/\tau$. Use the $n(R+1)$ vertices $(i,j/R)$, $1\le i\le n$, $0\le j\le R$. For each $2\le r\le m$, put an $r$-edge whenever the first coordinates are distinct and form a clique of $G_n$ and the second coordinates sum to more than one. If $z\in K(G_n)$, then its rounded graph
\[
 \{(i,\lfloor Rz_i\rfloor/R):1\le i\le n\}
\]
is independent in every such hypergraph. Intersect one container from each family. This gives $\exp(o(n))$ sets covering the possible rounded graphs by inclusion, each inducing $o(n^r)$ edges of each size $r\le m$, uniformly for the fixed $m,R$. Discard sets missing an entire first-coordinate fiber. In each remaining set let $a_i$ be the largest allowed second coordinate over $i$. Thus $K(G_n)$ lies in the union of the corresponding boxes of side lengths $a_i+\tau/m$.

For any such box sample $m$ distinct vertices uniformly, obtaining an induced graph $H$. With probability $1-o_n(1)$, the restriction of $a$ belongs to $K(H)$. Indeed a violating clique of size $r$ gives one of the indicated $o(n^r)$ edges, each having all its first coordinates sampled with probability $O_m(n^{-r})$. On this event the restriction of $(a_i+\tau/m)/(1+\tau)$ also lies in $K(H)$, by convexity using the constant vector $1/m$. Consequently
\[
 \frac1m\sum_{i\in V(H)}\log\frac{a_i+\tau/m}{1+\tau}
 \le -h(1-2|E(H)|/m^2).
\]
The left side is always nonpositive. For fixed $0<\epsilon<1-p$, the graph parameter on the right is at most $p+\epsilon$ except with probability $O(1/(m\epsilon^2))+o_n(1)$ for sufficiently large $m$. Indeed for sampling with replacement the expectation is at most $p+1/m+o_n(1)$, counting repeated vertices as nonedges, and the variance is $O(1/m)$ since disjoint pairs of sample indices give independent terms. The chance of a repeat is $o_n(1)$. Taking expectations bounds the normalized log volume of every box by
\[
 \frac1n\sum_i\log(a_i+\tau/m)
 \le \log(1+\tau)
       -(1-O(1/(m\epsilon^2))-o_n(1))h(p+\epsilon).
\]
The errors are uniform in the boxes. Let $n\to\infty$, then $m\to\infty$, then $\epsilon,\tau\downarrow0$. The box count and continuity prove (4).

\section{Passing to posets}

For the comparability graph $G$ of $P$ one has
\[
 \frac{e(P)}{n!}=|K(G)|=|S(G)|,\qquad
 |K(G)|\,|S(\overline G)|\ge1/n!.                                      \tag{5}
\]
We include the standard facts behind these identities and inequality.

The volume of order-preserving assignments $z_i\in[0,1]$ is $e(P)/n!$ by sorting the labels. The transformation of Stanley subtracts from each $z_i$ the maximum predecessor label, or zero when absent. The resulting nonnegative lengths $x_i$ sum to at most one on every chain and therefore give a point of $K(G)$. Conversely recover each label by adding its length to the maximum predecessor label in turn, giving the maximum chain sum ending there. In a linear extension order this triangular piecewise translation preserves volume. For any such lengths, the half-open intervals $[z_i-x_i,z_i)$ are disjoint on each chain. A uniform point of $[0,1]$ selects a stable set by interval membership with marginals $x_i$, proving $K(G)=S(G)$.

For a compact convex coordinatewise down-closed body $K$ with nonempty interior in the positive orthant let
\[
 K^\circ=\{y\ge0:x\cdot y\le1\text{ for every }x\in K\}.
\]
In this convention $K(G)^\circ=S(\overline G)$ since the latter is the down-closed convex hull of clique indicators. Indeed a point outside that hull can be separated by a nonnegative functional, by discarding negative coefficients using down-closedness. The volume bound $|K||K^\circ|\ge1/n!$ is the unconditional Mahler inequality of Saint-Raymond. For a short proof, maximize $\prod_i x_i$ over $K$ and put $y_i=1/(nx_i)$. First-order optimality gives $y\in K^\circ$. Write $K_i$ for the section at coordinate $i$ zero, identified with its coordinate hyperplane. This is also the projection deleting that coordinate, so $(K^\circ)_i=(K_i)^\circ$. The pyramids from $x$ to the sections $K_i$ have disjoint interiors and lie in $K$, and likewise for $y,K^\circ$. By Cauchy–Schwarz and induction starting with intervals,
\[
 |K||K^\circ|\ge
 \frac1{n^2}\left(\sum_i\sqrt{x_i y_i |K_i| |(K_i)^\circ|}\right)^2
 \ge \frac1{n!}.
\]
This proves (5).

For Theorem~\ref{graph} apply (4) with $p=1-\delta$ for the upper bound. For the lower bound apply (4) to the complement, since $S(\overline G)\subseteq K(\overline G)$ and $K(G)^\circ=S(\overline G)$ for all graphs. Both bounds are sharp by the comparability graph examples below, where convergence of density allows us to round the limiting masses directly. The same extremal rates hold for $S(G_n)$, by the upper inclusion and $S(G)^\circ=K(\overline G)$, and the same examples.

For the upper poset extremum use (4) with $p=1-\delta$ on $G$. For the lower extremum use it with $p=\delta$ on $\overline G$ and then (5). These yield the desired upper and lower bounds on the respective rates.

To attain the upper rate, take the probability masses of (1) at fixed $0<x<1-\delta$, round their multiples by $n$ to integers $n_i$ summing to $n$, and use successive antichain layers of those sizes with all comparisons between layers. The comparable-pair density tends to $1-x>\delta$ and the number of linear extensions is $\prod_i n_i!$. Stirling gives the normalized rate $e^{-h(x)}$. Let $x\uparrow1-\delta$. For the lower rate use disjoint chains with the analogous sizes at $0<x<\delta$. Their comparable-pair density tends to $x$ and the count is $n!/\prod_i n_i!$. Let $x\uparrow\delta$ for the claimed lower rate. Choosing $x=x(n)$ tending to its endpoint sufficiently slowly preserves the density constraints after rounding.

In particular $h(p)=-\log p$ exactly when $1/p$ is integral by equality in Jensen. Thus Conjecture 13(a) holds, and the expression in Conjecture 12(a) holds at the balanced antichain example's density $1-1/k$, but at the density $1/k$ printed in~\cite{MPI} it holds only for $k=2$.

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
Lean proves both limits in Theorem~\ref{rates} for all $0<\delta<1$
in \texttt{extremal\_rates}. For the layer and chain constructions it proves convergence of the
size proportions to the minimizing masses, allowing a zero limiting
mass for the rounding remainder. For Theorem~\ref{graph},
\texttt{lebesgue\_graph\_rates} gives the bounds for both polytopes.
Lean identifies their mesh volumes with Lebesgue measure for every
finite graph. The constructions in \texttt{sharp\_layers} and
\texttt{sharp\_chains} attain the respective bounds for both volumes.
At $\delta=1/k$, $k\ge2$, Lean also verifies the comparison with the
predictions in~\cite{MPI}. Conjecture~13(a) holds, while 12(a) as
printed holds only for $k=2$.
The package contains 79 Lean source files, including two replay tools.

\kiwideclarations{Archive}{the two extremal rates}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}